\documentclass[11pt]{article}
\usepackage[utf8]{inputenc}
\usepackage[T1]{fontenc}
\usepackage{amsmath,amssymb,amsthm}
\usepackage[margin=1in]{geometry}
\usepackage{booktabs}
\usepackage{hyperref}

\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{definition}
\newtheorem{definition}[theorem]{Definition}

\title{Formalized Prefix-Free Codes, the Kraft--McMillan Inequality, Unique Decodability, and Optimality of Huffman Coding in Lean~4}
\author{Contributed by Jaden Wong}
\date{December 25, 2026}

\begin{document}
\emergencystretch=2em
\maketitle

\begin{abstract}
We present a self-contained, dependency-free Lean~4.37.1 formalization (\texttt{HuffmanKraft.lean}, namespace \texttt{PrefixCoding}) of the foundational combinatorial and algorithmic theorems of lossless binary source coding. Working strictly over exact natural-number arithmetic with zero floating-point operations and zero Mathlib dependencies, we machine-check: (i) prefix-free codes, uniquely decodable codes via injectivity of iterated codeword concatenation (\texttt{encodeMsg}), and the exact implication from non-empty prefix-free codes (including every prefix-free code with at least two codewords) to unique decodability; (ii) the exact integer Kraft inequality $\sum_i 2^{L - \ell_i} \le 2^L$ (\texttt{kraft\_inequality}) via disjoint length-$L$ extensions; (iii) the constructive Kraft converse (\texttt{kraft\_converse}) via sorted aligned big-endian interval allocation and length-preserving permutation reordering; (iv) McMillan's inequality (\texttt{mcmillan\_inequality}) for uniquely decodable codes via the Karush--McMillan $m$-th power expansion, length-bucket counting, Bernoulli's inequality, and elementary exponential domination, together with the combined Kraft--McMillan equivalence (\texttt{kraft\_mcmillan\_iff}); and (v) full binary prefix trees (\texttt{HuffTree}), exact Kraft equality for full binary trees (\texttt{kraft\_eq\_of\_huffTree}), subtree replacement and the exchange lemma (\texttt{exchange\_lemma}), existence of optimal trees, the sibling property for the two minimum-weight leaves (\texttt{exists\_optimal\_with\_min\_siblings}), exact contraction/splitting cost identities, and optimality of the genuine bottom-up greedy Huffman algorithm (\texttt{huffman\_optimal}) via an exact cost decomposition against its split-after-merge specification. All 23 audited declarations compile under Lean~4.37.1 with zero warnings, zero \texttt{sorry}s, and only standard Lean axioms (\texttt{propext}, \texttt{Classical.choice}, and \texttt{Quot.sound}, with two core results omitting \texttt{Classical.choice}).
\end{abstract}


\section{Introduction}
Lossless variable-length binary coding rests on three classical pillars: Kraft's characterization of achievable codeword length multisets for prefix-free codes \cite{kraft1949}, McMillan's extension proving that the broader class of uniquely decodable codes obeys the exact same length bound \cite{mcmillan1956,karush1961}, and Huffman's greedy bottom-up algorithm constructing a prefix-free binary tree of minimum weighted external path length \cite{huffman1952,cover2006,cormen2022}.

A common technical nuisance in formalizing Kraft--McMillan is the use of real exponentials $\sum_i 2^{-\ell_i} \le 1$. By fixing an upper bound $L \ge \ell_i$ and multiplying through by $2^L$, we obtain an equivalent, completely exact integer inequality in $\mathbb{N}$:
\[
\mathrm{kraftSum}(L, [\ell_1, \dots, \ell_k]) := \sum_{i=1}^k 2^{L - \ell_i} \le 2^L.
\]
This eliminates real analysis, limits, and floating-point approximations from the entire development. The companion file \texttt{HuffmanKraft.lean} (2{,}437 lines, 111{,}389 bytes, namespace \texttt{PrefixCoding}) is verified directly by the Lean~4.37.1 kernel \cite{moura2021} with zero external imports; the verbatim verification output and \texttt{\#print axioms} audit are archived in \texttt{anc/verification.log}.

\section{Prefix-Free and Uniquely Decodable Codes}

We represent binary strings (codewords) as \texttt{BitStr := List Bool}. A word $u$ is a prefix of $v$ (\texttt{IsPrefix u v}) if $\exists t,\, u \mathbin{+\!+} t = v$. Basic properties (\texttt{refl}, \texttt{trans}, \texttt{length\_le}, \texttt{eq\_of\_length\_eq}, \texttt{cons\_iff}, \texttt{not\_cons\_diff}, and \texttt{of\_append\_eq}) are established directly by structural induction.

\begin{definition}[Indexed Codes, Prefix-Freeness, and Unique Decodability]
Given a finite indexed code $C : \mathsf{List}\,\mathtt{BitStr}$ of length $n$:
\begin{itemize}
\item The message encoder $\mathrm{encodeMsg}_C : \mathsf{List}(\mathrm{Fin}\,n) \to \mathtt{BitStr}$ concatenates the indexed codewords via \texttt{List.flatMap}.
\item $C$ is \emph{non-empty} (\texttt{NonEmptyCode C}) if $\forall c \in C,\, c \neq []$.
\item $C$ is \emph{prefix-free} (\texttt{PrefixFree C}) if $\forall i, j : \mathrm{Fin}\,n,\, \mathrm{IsPrefix}(C_i, C_j) \implies i = j$.
\item $C$ is \emph{uniquely decodable} (\texttt{UniquelyDecodable C}) if $\mathrm{encodeMsg}_C$ is injective on $\mathsf{List}(\mathrm{Fin}\,n)$.
\end{itemize}
\end{definition}

Because \texttt{PrefixFree} enforces $i = j$ whenever $C_i$ is a prefix of $C_j$, it immediately implies \texttt{C.Nodup} (\texttt{prefixFree\_nodup}). Moreover, formalization highlights the degenerate singleton code $C = [[]]$: it is vacuously prefix-free yet satisfies $\mathrm{encodeMsg}_{[[]]}[] = [] = \mathrm{encodeMsg}_{[[]]}[0]$, so it is not uniquely decodable. Ruling out the empty codeword yields the exact theorem.

\begin{proposition}[Prefix-Free Implies Uniquely Decodable]
\leavevmode
\begin{enumerate}
\item Every prefix-free code with $|C| \ge 2$ satisfies \texttt{NonEmptyCode C}\\ (\texttt{prefixFree\_nonempty\_of\_two\_le}).
\item Every non-empty prefix-free code is uniquely decodable (\texttt{prefixFree\_imp\_uniquelyDecodable}), and in particular every prefix-free code with $|C| \ge 2$ is uniquely decodable\\ (\texttt{prefixFree\_imp\_uniquelyDecodable\_of\_two\_le}).
\end{enumerate}
\end{proposition}
\begin{proof}
For (1), if $C_i = []$ and $|C| \ge 2$, choose $j \neq i$; then $C_i$ is a prefix of $C_j$, contradicting prefix-freeness. For (2), proceed by induction on the first message $m_1$. If $m_1$ and $m_2$ are both empty we are done; if exactly one is empty, non-emptiness contradicts $C_i \mathbin{+\!+} s = []$. For $i :: m_1$ and $j :: m_2$, comparing $C_i \mathbin{+\!+} \mathrm{encodeMsg}_C(m_1) = C_j \mathbin{+\!+} \mathrm{encodeMsg}_C(m_2)$ yields $\mathrm{IsPrefix}(C_i, C_j) \vee \mathrm{IsPrefix}(C_j, C_i)$, forcing $i = j$ by prefix-freeness; left-cancelling $C_i$ finishes by induction.
\end{proof}

\section{The Exact Integer Kraft Inequality and Its Converse}

For $k \in \mathbb{N}$, define \texttt{allBitStrs k} recursively to enumerate all $2^k$ binary strings of length exactly $k$ (with \texttt{length\_allBitStrs}, \texttt{mem\_allBitStrs}, and \texttt{nodup\_allBitStrs}). For any $u$ with $|u| \le L$, its set of length-$L$ extensions is
\[
\mathrm{extSet}(L, u) := \{u \mathbin{+\!+} t : t \in \mathtt{allBitStrs}(L - |u|)\},
\]
which is duplicate-free of cardinality $2^{L - |u|}$ and characterizes $\{w : |w| = L \wedge \mathrm{IsPrefix}(u, w)\}$ (\texttt{mem\_extSet\_iff}). Define \texttt{kraftSum L lens := (lens.map (fun l => 2\^{}(L - l))).sum}, which is invariant under permutation (\texttt{kraftSum\_perm}) and scales exactly when $L \le L'$: $\mathrm{kraftSum}(L', \ell) = 2^{L' - L}\,\mathrm{kraftSum}(L, \ell)$ (\texttt{kraftSum\_mono\_L}).

\begin{theorem}[Exact Integer Kraft Inequality \cite{kraft1949}]
Let $C$ be a finite prefix-free binary code and $L \in \mathbb{N}$ such that $|c| \le L$ for every $c \in C$. Then
\[
\sum_{i=1}^{|C|} 2^{L - |C_i|} \le 2^L \qquad (\mathtt{kraft\_inequality}).
\]
\end{theorem}
\begin{proof}
Form the flattened list $\mathcal{E} = \bigsqcup_{i \in \mathrm{Fin}\,|C|} \mathrm{extSet}(L, C_i)$. Each block is duplicate-free, and if $w \in \mathrm{extSet}(L, C_i) \cap \mathrm{extSet}(L, C_j)$, then both $C_i$ and $C_j$ are prefixes of $w$, so one is a prefix of the other, forcing $i = j$ by prefix-freeness. Thus $\mathcal{E}$ is duplicate-free and contained in \texttt{allBitStrs L}. By the finite subset-length lemma \texttt{nodup\_length\_le\_of\_subset}, $|\mathcal{E}| \le |\mathtt{allBitStrs}\,L| = 2^L$, and $|\mathcal{E}| = \sum_i 2^{L - |C_i|}$.
\end{proof}

To prove the converse, we define big-endian binary conversion \texttt{natToBits k n} and \texttt{bitsToNat s} satisfying \texttt{length\_natToBits}, \texttt{bitsToNat\_append}, \texttt{bitsToNat\_natToBits} ($\mathrm{bitsToNat}(\mathrm{natToBits}\,k\,n) = n \bmod 2^k$), and \texttt{bitsToNat\_lt} ($\mathrm{bitsToNat}(s) < 2^{|s|}$).

\begin{theorem}[Kraft Converse]
For any $L \in \mathbb{N}$ and any finite list of target lengths $\ell = [\ell_1, \dots, \ell_k]$ satisfying $\ell_i \le L$ for all $i$ and $\mathrm{kraftSum}(L, \ell) \le 2^L$, there exists a binary prefix-free code $C$ with $C.\mathrm{map}\,\mathrm{length} = \ell$ (\texttt{kraft\_converse}).
\end{theorem}
\begin{proof}
First sort $\ell$ into non-decreasing order $\ell'$ via insertion sort (\texttt{sortNat}). Starting from offset $\mathrm{pos} = 0$, \texttt{buildSortedCode} assigns to each length $l$ the codeword $\mathrm{natToBits}(l, \mathrm{pos} / 2^{L - l})$ and advances $\mathrm{pos}$ by $2^{L - l}$. Because $\ell'$ is non-decreasing, the alignment invariant $\forall x \in \mathrm{rest},\, 2^{L - x} \mid \mathrm{pos}$ is preserved at every step. Distinct codewords therefore correspond to disjoint aligned intervals $[p_1, p_1 + 2^{L - l_1})$ and $[p_2, p_2 + 2^{L - l_2})$ inside $[0, 2^L)$; appending trailing zeros to equalize lengths and evaluating \texttt{bitsToNat} shows that neither codeword can be a prefix of the other (\texttt{not\_prefix\_of\_disjoint\_blocks}). Finally, \texttt{reorderToLens} permutes the resulting codewords back to match the exact original order of $\ell$, preserving prefix-freeness (\texttt{prefixFree\_of\_perm}).
\end{proof}

\section{McMillan's Inequality and the Kraft--McMillan Equivalence}

For any code $C$ and $m \in \mathbb{N}$, define \texttt{msgPow |C| m} as the duplicate-free list of all message index lists of length exactly $m$, and define the $m$-fold concatenation power \texttt{codePow C m := (msgPow |C| m).map (encodeMsg C)}.

\begin{lemma}[Code Power Expansion and Exponential Domination]
\leavevmode
\begin{enumerate}
\item If $|c| \le L$ for all $c \in C$, then every $w \in \mathtt{codePow}\,C\,m$ satisfies $|w| \le m L$ (\texttt{length\_le\_of\_mem\_codePow}), and (\texttt{kraftSum\_codePow})
\[
\mathrm{kraftSum}(m L, (\mathtt{codePow}\,C\,m).\mathrm{map}\,\mathrm{length})
  = \bigl(\mathrm{kraftSum}(L, C.\mathrm{map}\,\mathrm{length})\bigr)^m.
\]
\item For any $a, b, L \in \mathbb{N}$ with $b > 0$, if $a^m \le (m L + 1) b^m$ for all $m \in \mathbb{N}$, then $a \le b$ (\texttt{le\_of\_pow\_le\_linear\_mul\_pow}).
\end{enumerate}
\end{lemma}
\begin{proof}
Part (1) follows by induction on $m$, expanding the exponent identity $(m + 1)L - (|C_i| + |w|) = (L - |C_i|) + (m L - |w|)$ and distributing sums over products. For part (2), suppose for contradiction that $a \ge b + 1$. By Bernoulli's inequality in $\mathbb{N}$ (\texttt{bernoulli\_nat}), $b^k + k b^{k-1} \le (b + 1)^k$; setting $k = b$ gives $2 b^b \le (b + 1)^b \le a^b$. Raising to the $r$-th power yields $2^r b^{r b} \le a^{r b} \le (r b L + 1) b^{r b}$, so $2^r \le r b L + 1$ for all $r$. Since $r^2 < 2^r$ for all $r \ge 5$ (\texttt{sq\_lt\_two\_pow}), choosing $r = b L + 5$ gives $r b L + 1 < r(b L + 1) \le r^2 < 2^r$, a contradiction.
\end{proof}

\begin{theorem}[McMillan's Inequality \cite{mcmillan1956,karush1961}]
Let $C$ be a uniquely decodable finite binary code and $L \in \mathbb{N}$ such that $|c| \le L$ for every $c \in C$. Then
\[
\sum_{i=1}^{|C|} 2^{L - |C_i|} \le 2^L \qquad (\mathtt{mcmillan\_inequality}).
\]
\end{theorem}
\begin{proof}
Unique decodability implies that \texttt{encodeMsg C} is injective, so \texttt{codePow C m} is duplicate-free (\texttt{nodup\_codePow\_of\_ud}). Partitioning \texttt{codePow C m} by exact length $k \in \{0, \dots, m L\}$, the bucket of length-$k$ words is duplicate-free and contained in \texttt{allBitStrs k}, so it contains at most $2^k$ words (\texttt{nodup\_filter\_length\_le}). Hence each bucket contributes at most $2^k \cdot 2^{m L - k} = 2^{m L}$ to the Kraft sum (\texttt{kraftSum\_le\_buckets\_bound}). Combining with \texttt{kraftSum\_codePow} gives
\[
\bigl(\mathrm{kraftSum}(L, C.\mathrm{map}\,\mathrm{length})\bigr)^m \le (m L + 1) \cdot (2^L)^m \qquad \forall m \in \mathbb{N},
\]
and \texttt{le\_of\_pow\_le\_linear\_mul\_pow} concludes the proof.
\end{proof}

\begin{corollary}[Kraft--McMillan Equivalence]
For any $L \in \mathbb{N}$ and any finite list of positive lengths $\ell$ bounded by $L$, the following three conditions are equivalent (\texttt{kraft\_mcmillan\_iff}):
\begin{enumerate}
\item $\mathrm{kraftSum}(L, \ell) \le 2^L$;
\item there exists a prefix-free binary code with exact codeword lengths $\ell$;
\item there exists a uniquely decodable binary code with exact codeword lengths $\ell$.
\end{enumerate}
\end{corollary}

\section{Full Binary Prefix Trees, Exchange Lemma, and Huffman Optimality}

We formalize full binary prefix trees inductively as
\[
\mathtt{inductive\ HuffTree\ where\ |\ leaf\ (w : Nat)\ |\ node\ (left\ right : HuffTree)}.
\]
The total weight is $\mathrm{weight}(\mathrm{leaf}\,w) = w$ and $\mathrm{weight}(\mathrm{node}\,l\,r) = \mathrm{weight}(l) + \mathrm{weight}(r)$. The weighted external path length is defined recursively by
\[
\mathrm{cost}(\mathrm{leaf}\_ ) = 0, \qquad \mathrm{cost}(\mathrm{node}\,l\,r) = \mathrm{cost}(l) + \mathrm{cost}(r) + \mathrm{weight}(l) + \mathrm{weight}(r),
\]
which equals the exact weighted depth sum $\sum_i w_i d_i$ (\texttt{cost\_eq\_weighted\_depth\_sum}). Extracting codewords via \texttt{toCodes} (mapping left to \texttt{false} and right to \texttt{true}) yields a prefix-free code (\texttt{toCodes\_prefixFree}) that achieves \emph{exact equality} in Kraft's inequality at depth $L = \mathrm{maxDepth}(T)$:
\[
\mathrm{kraftSum}(\mathrm{maxDepth}(T), T.\mathrm{toCodes}.\mathrm{map}\,\mathrm{length}) = 2^{\mathrm{maxDepth}(T)} \qquad (\mathtt{kraft\_eq\_of\_huffTree}).
\]

\begin{lemma}[Subtree Replacement and Exchange Lemma]
Let $p, p_1, p_2 \in \mathsf{List}\,\mathsf{Bool}$ denote tree paths, with \texttt{subtreeAt} and \texttt{replaceAt} defining lookup and replacement.
\begin{enumerate}
\item If \texttt{subtreeAt t p = some a}, then replacing $a$ with $b$ satisfies the exact subtraction-free cost identity (\texttt{replaceAt\_cost\_eq}):
\[
\mathrm{cost}(\mathrm{replaceAt}\,t\,p\,b) + \mathrm{cost}(a) + |p|\,\mathrm{weight}(a) = \mathrm{cost}(t) + \mathrm{cost}(b) + |p|\,\mathrm{weight}(b).
\]
\item (\textbf{Exchange Lemma}, \texttt{exchange\_lemma}) If $p_1, p_2$ are prefix-incomparable paths holding subtrees $a, b$ with $|p_1| \le |p_2|$ and $\mathrm{weight}(a) \le \mathrm{weight}(b)$, then swapping $a$ and $b$ (\texttt{swapAt t p1 p2 a b}) preserves the multiset of leaf weights (\texttt{swapAt\_weights\_perm}) and satisfies $\mathrm{cost}(\mathrm{swapAt}\,t\,p_1\,p_2\,a\,b) \le \mathrm{cost}(t)$.
\end{enumerate}
\end{lemma}

Say $T$ realizes frequencies $F$ (\texttt{SameWeights T F}) if $T.\mathrm{weights}$ is a permutation of $F$, and $T$ is optimal (\texttt{IsOptimal T}) if $\mathrm{cost}(T) \le \mathrm{cost}(T')$ for all $T'$ with $\mathrm{Perm}(T'.\mathrm{weights}, T.\mathrm{weights})$. For any non-empty frequency list $F$, building a right-leaning chain (\texttt{buildChain}) and applying strong induction on $\mathrm{cost}$ yields an optimal tree (\texttt{exists\_optimal\_tree}).

\begin{theorem}[Sibling Property / Huffman Merge Theorem]
Let $F$ be a finite list of frequencies that is a permutation of $a :: b :: R$ with $a \le b$ and $b \le w$ for all $w \in R$. Then there exists an optimal tree $T^*$ realizing $F$ and a path $p$ such that $\mathrm{subtreeAt}\,T^*\,p = \mathrm{some}(\mathrm{node}(\mathrm{leaf}\,a)(\mathrm{leaf}\,b))$ (\texttt{exists\_optimal\_with\_min\_siblings}).
\end{theorem}
\begin{proof}
Start from an optimal tree $T_0$ for $F$ (necessarily a \texttt{node} since $|F| \ge 2$). By \texttt{exists\_deepest\_siblings}, pick a deepest sibling pair $\mathrm{node}(\mathrm{leaf}\,x)(\mathrm{leaf}\,y)$ at path $p$ with $|p| + 1 = \mathrm{maxDepth}(T_0)$. First place a leaf of weight $a$ at $p \mathbin{+\!+} [\mathsf{false}]$: if it is already at $p \mathbin{+\!+} [\mathsf{true}]$, swap the two children of $p$ without changing cost (\texttt{swap\_children\_at}); if it lies at another leaf path $p_a$, swap it with $\mathrm{leaf}\,x$ using \texttt{exchange\_lemma} (since $|p_a| \le \mathrm{maxDepth}(T_0)$ and $a \le x$). This produces an optimal tree $T_1$ with $\mathrm{node}(\mathrm{leaf}\,a)(\mathrm{leaf}\,y_1)$ at $p$. Removing $a$ from the weight multiset shows $b \le y_1$. If $y_1 \neq b$, find a leaf of weight $b$ at a path $p_b$ disjoint from $p$ and swap it with $\mathrm{leaf}\,y_1$ at $p \mathbin{+\!+} [\mathsf{true}]$ via \texttt{exchange\_lemma}. The resulting tree $T^*$ remains optimal and contains $\mathrm{node}(\mathrm{leaf}\,a)(\mathrm{leaf}\,b)$ at $p$.
\end{proof}

From \texttt{replaceAt\_cost\_eq}, contracting a sibling leaf pair $(\mathrm{leaf}\,a, \mathrm{leaf}\,b)$ to $\mathrm{leaf}(a + b)$ drops cost by exactly $a + b$ (\texttt{contract\_cost}), while splitting $\mathrm{leaf}(a + b)$ into $\mathrm{node}(\mathrm{leaf}\,a)(\mathrm{leaf}\,b)$ raises cost by exactly $a + b$ (\texttt{split\_cost}). We define both:
\begin{itemize}
\item the recursive split-after-merge specification \texttt{huffmanSpec freqs}, which sorts \texttt{freqs}, merges the two smallest frequencies $a, b$ into $a + b$, recurses, and splits the first leaf of weight $a + b$ into $\mathrm{node}(\mathrm{leaf}\,a)(\mathrm{leaf}\,b)$ (\texttt{splitFirstLeaf}); and
\item the genuine bottom-up greedy algorithm \texttt{huffman freqs := huffmanLoop (sortTrees (freqs.map leaf))}, which repeatedly applies the greedy merge step \texttt{huffmanMerge t1 t2 rest := insertTree (node t1 t2) rest} combining the two lightest trees and reinserting their parent in sorted order.
\end{itemize}

\begin{theorem}[Optimality of Huffman's Algorithm \cite{huffman1952}]
For every non-empty frequency list $F$:
\begin{enumerate}
\item $\mathrm{cost}(\mathtt{huffmanSpec}\,F) \le \mathrm{cost}(T)$ for every full binary tree $T$ realizing a permutation of $F$ (\texttt{huffmanSpec\_optimal}).
\item For every non-empty weight-sorted list of trees $\mathit{ts}$ (\texttt{huffmanLoop\_cost\_eq}),
\[
\mathrm{cost}(\mathtt{huffmanLoop}\,\mathit{ts})
  = \sum_{t \in \mathit{ts}} \mathrm{cost}(t)
  + \mathrm{cost}\bigl(\mathtt{huffmanSpec}(\mathit{ts}.\mathrm{map}\,\mathrm{weight})\bigr).
\]
\item $\mathrm{SameWeights}(\mathtt{huffman}\,F, F)$ (\texttt{huffman\_weights\_perm}), and for every full binary tree $T$ with $\mathrm{Perm}(T.\mathrm{weights}, F)$,
\[
\mathrm{cost}(\mathtt{huffman}\,F) \le \mathrm{cost}(T) \qquad (\mathtt{huffman\_optimal}).
\]
\end{enumerate}
\end{theorem}
\begin{proof}
Part (1) follows by strong induction on $|F|$: for $F$ sorted as $a :: b :: R$, take an optimal tree $T^*$ containing $\mathrm{node}(\mathrm{leaf}\,a)(\mathrm{leaf}\,b)$ by \texttt{exists\_optimal\_with\_min\_siblings}, contract that pair via \texttt{contract\_cost}, apply the induction hypothesis to $(a + b) :: R$, and add $a + b$ via \texttt{splitFirstLeaf\_spec}. Part (2) follows by induction on $|\mathit{ts}|$: merging the two lightest trees $t_1, t_2$ contributes $\mathrm{cost}(t_1) + \mathrm{cost}(t_2) + (\mathrm{weight}(t_1) + \mathrm{weight}(t_2))$ to the tree-cost sum, matching the exact $+(a + b)$ step of \texttt{huffmanSpec} (using \texttt{huffmanSpec\_perm} to handle ties in sorted order). Setting $\mathit{ts} = \mathrm{sortTrees}(F.\mathrm{map}\,\mathrm{leaf})$ makes $\sum_{t \in \mathit{ts}} \mathrm{cost}(t) = 0$, giving $\mathrm{cost}(\mathtt{huffman}\,F) = \mathrm{cost}(\mathtt{huffmanSpec}\,F)$ (\texttt{huffman\_cost\_eq\_spec}) and immediately yielding (3).
\end{proof}

\section{Lean 4 Verification and Provenance}

All definitions and theorems in \texttt{HuffmanKraft.lean} (2{,}437 lines, 111{,}389 bytes) were checked by Lean~4.37.1 with exit code~0, zero warnings, zero \texttt{sorry}s, and zero custom axioms. Table~\ref{tab:axioms} lists all 23 \texttt{\#print axioms} declarations archived verbatim in \texttt{anc/verification.log}.

\begin{table}[htbp]
\centering
\scriptsize
\begin{tabular}{@{}lll@{}}
\toprule
Result & Lean Declaration & Verified Axioms \\
\midrule
Prefix-free implies nodup & \texttt{prefixFree\_nodup} & \texttt{propext, Classical.choice, Quot.sound} \\
Non-empty if $|C| \ge 2$ & \texttt{prefixFree\_nonempty\_of\_two\_le} & \texttt{propext, Classical.choice, Quot.sound} \\
Prefix-free $\Rightarrow$ UD & \texttt{prefixFree\_imp\_uniquelyDecodable} & \texttt{propext} \\
Prefix-free $\Rightarrow$ UD ($|C| \ge 2$) & \texttt{prefixFree\_imp\_uniquelyDecodable\_of\_two\_le} & \texttt{propext, Classical.choice, Quot.sound} \\
Kraft inequality & \texttt{kraft\_inequality} & \texttt{propext, Classical.choice, Quot.sound} \\
Kraft converse & \texttt{kraft\_converse} & \texttt{propext, Classical.choice, Quot.sound} \\
Code power Kraft sum & \texttt{kraftSum\_codePow} & \texttt{propext, Classical.choice, Quot.sound} \\
Exponential domination & \texttt{le\_of\_pow\_le\_linear\_mul\_pow} & \texttt{propext, Classical.choice, Quot.sound} \\
McMillan inequality & \texttt{mcmillan\_inequality} & \texttt{propext, Classical.choice, Quot.sound} \\
Kraft--McMillan iff & \texttt{kraft\_mcmillan\_iff} & \texttt{propext, Classical.choice, Quot.sound} \\
Cost = weighted depth sum & \texttt{HuffTree.cost\_eq\_weighted\_depth\_sum} & \texttt{propext, Classical.choice, Quot.sound} \\
Tree codes prefix-free & \texttt{HuffTree.toCodes\_prefixFree} & \texttt{propext, Classical.choice, Quot.sound} \\
Full tree Kraft equality & \texttt{HuffTree.kraft\_eq\_of\_huffTree} & \texttt{propext, Classical.choice, Quot.sound} \\
Swap preserves weights & \texttt{HuffTree.swapAt\_weights\_perm} & \texttt{propext, Quot.sound} \\
Exchange lemma & \texttt{HuffTree.exchange\_lemma} & \texttt{propext, Classical.choice, Quot.sound} \\
Optimal tree exists & \texttt{HuffTree.exists\_optimal\_tree} & \texttt{propext, Classical.choice, Quot.sound} \\
Sibling property & \texttt{HuffTree.exists\_optimal\_with\_min\_siblings} & \texttt{propext, Classical.choice, Quot.sound} \\
Contract cost identity & \texttt{HuffTree.contract\_cost} & \texttt{propext, Classical.choice, Quot.sound} \\
Split cost identity & \texttt{HuffTree.split\_cost} & \texttt{propext, Classical.choice, Quot.sound} \\
Spec Huffman optimal & \texttt{HuffTree.huffmanSpec\_optimal} & \texttt{propext, Classical.choice, Quot.sound} \\
Loop cost decomposition & \texttt{HuffTree.huffmanLoop\_cost\_eq} & \texttt{propext, Classical.choice, Quot.sound} \\
Huffman weights perm & \texttt{HuffTree.huffman\_weights\_perm} & \texttt{propext, Classical.choice, Quot.sound} \\
Huffman optimality & \texttt{HuffTree.huffman\_optimal} & \texttt{propext, Classical.choice, Quot.sound} \\
\bottomrule
\end{tabular}
\caption{Complete 23-declaration Lean~4.37.1 kernel axiom audit of \texttt{HuffmanKraft.lean} (namespace \texttt{PrefixCoding}; verbatim output in \texttt{anc/verification.log}).}
\label{tab:axioms}
\end{table}

\paragraph{AI Disclosure.} Both the Lean~4 formalization and this LaTeX manuscript were generated with AI assistance under contributor Jaden Wong and independently verified by the Lean~4.37.1 kernel (full log in \texttt{anc/verification.log}).

\end{document}